\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=164mm,top=23mm,bottom=23mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.65em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Linear Whitney extension and complemented ideals of flat functions},pdfsubject={One-point tests and a dichotomy for every proper closed set}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\dd}{\,d}
\hypersetup{bookmarksdepth=2}
\newcommand{\N}{\mathbb N}

\newcommand{\E}{\mathcal E}
\newcommand{\J}{\mathcal J}

\newcommand{\jA}{j_A^\infty}
\newcommand{\maxnorm}[1]{|#1|_\infty}
\DeclareMathOperator{\dist}{dist}

\newcommand{\subexp}{\preceq}
\newcommand{\subsmall}{\triangleleft}
\newcommand{\Le}{\mathsf L}

\newcommand{\Om}{\Omega}
\newcommand{\kap}{\kappa}
\newcommand{\Lc}{\operatorname{lc}}
\newcommand{\wtM}{\mathfrak M}

\newcommand{\Id}{\mathrm{Id}}

\newcommand{\common}{\mathcal S}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={Linear Whitney extension and complemented ideals of flat functions}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Linear Whitney extension\\[1pt]and complemented ideals of flat functions\par}
\medskip
{\large One-point tests and a dichotomy for every proper closed set\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
For a nonquasianalytic log-convex weight sequence, suppose the
ideal of functions flat on one nonempty proper closed set admits
a continuous linear projection. We prove that the full Whitney
map then splits on every closed set in every dimension. It suffices
even to choose representatives of realizable jets by a positively
homogeneous map preserving bounded sets. The proof uses a ball
in the complement and tests a single family of real exponentials
at two different scales.

We also characterize continuous linear extension with a change
of weight. The source sequence can be arbitrary. We give separate
numerical tests for the Roumieu and Beurling cases and show how
a single one-dimensional operator yields one on every closed set.
The reduction works for countable families of weights, without
moderate growth. For ordered families we prove a further rigidity
result at one point by comparing a polynomial in frequency with
an oscillating function. An example shows where ordering is needed.
\end{abstract}

\tableofcontents

\section{Three extension problems}\label{sec:intro}

Let $A\subset\R^d$ be closed. Taking all derivatives on $A$ gives
a linear map $\jA$ from a space of smooth functions to a space of
Whitney jets. There are three distinct questions.
\begin{enumerate}
\item Is every allowed jet the jet of a function in the class?
\item Can one make this choice by a continuous linear operator?
\item Can one make a continuous linear choice if only jets
already known to come from functions are given, with the quotient
topology on those jets?
\end{enumerate}
The last question asks whether the kernel of $\jA$ is complemented.
For instance a projection $P$ onto the kernel gives the representative
$f-Pf$. It gives no immediate information about the size of the
image of $\jA$.

Our first theorem answers the last two questions together. We
include factorials in the weights. Throughout, a \emph{weight}
$M$ means a positive sequence starting at $M_0=1$, with
nondecreasing quotients $\mu_j=M_j/M_{j-1}$ and
\begin{equation}\label{eq:tail}
               R_n=R_n(M)=\sum_{j>n}\frac1{\mu_j}<\infty .
\end{equation}
The class $\E^{[M]}$ is of type $\{M\}$ (Roumieu) or $(M)$
(Beurling). Derivatives of order $j$ on each compact set are
bounded by $C h^j M_j$, for some $h>0$ in the first case and
for every $h>0$ in the second. We specify the jet spaces and
topologies in Section~\ref{sec:spaces}.

\begin{theorem}[Closed-set dichotomy]\label{thm:main}
Fix the type, the weight $M$ and any nonempty proper closed
$A\subset\R^d$, $d\ge1$. The following are equivalent.
\begin{enumerate}
\item The ideal of functions flat on $A$ is complemented in
$\E^{[M]}(\R^d)$.
\item There is a map $T$ on $\E^{[M]}(\R^d)$ with values in the
same space, sending bounded sets to bounded sets, such that
\begin{equation}\label{eq:selector}
 \jA Tf=\jA f,\qquad
 \jA f=\jA g\ \Longrightarrow\ Tf=Tg,\qquad
 T(cf)=cTf\quad(c>0).
\end{equation}
\item The full Borel map at one point of the real line has a
continuous linear right inverse.
\item For every $m\ge1$ and every closed $K\subset\R^m$ the full
map $\E^{[M]}(\R^m)\to\E^{[M]}(K)$ has a continuous linear
right inverse.
\end{enumerate}
For Beurling classes these assertions hold exactly when
\begin{equation*}\tag{SN}\label{eq:strong}
                \sup_{n\ge1}\frac{\mu_nR_{n-1}}n<\infty .
\end{equation*}
For Roumieu classes one needs in addition
\begin{equation*}\tag{P}\label{eq:pet}
 \inf_{\substack{l\in\N\\l\ge2}}\limsup_{k\to\infty}
 \frac{1}{\mu_{lk}}\left(\frac{M_{lk}}{M_k}\right)^{1/((l-1)k)}
                 =0 .
\end{equation*}
\end{theorem}

In particular for $M_j=(j!)^s$, $s>1$, every such ideal is
complemented in the Beurling class and none is complemented in
the Roumieu class. Indeed \eqref{eq:strong} follows by integral
comparison, whereas the ratio in \eqref{eq:pet} is bounded below
by $((l-1)/(el))^s$. This includes a ball, the Cantor set and a
single point. The distinction persists even for the choice in
\textup{(ii)}. Positive homogeneity and continuity at zero would
already give the boundedness required there. At the opposite
extreme, $\mu_j=\exp j$ satisfies both tests, as is seen by
taking $l=2$ in \eqref{eq:pet}.

Petzsche \cite{Pet} proved the point criteria, see
\cite[Theorem 4.4 and Remark 4.5]{Survey}. For Beurling extension
see Franken \cite{Franken} and, for strongly regular sequences,
\cite[Theorem 9.3]{Survey}. In the Roumieu case Langenbruch
\cite{Lang} proved nonexistence for compact convex sets with
interior under the quotient conditions in
\cite[(9.9)--(9.10)]{Survey}. Here neither restriction is needed.
We start with a weaker hypothesis on functions and reprove the
point criteria in the mixed result below.

\subsection{A change of weight}

Let $P$ be \emph{any} positive sequence with $P_0=1$. Here an
extension means a map with $\jA E F=F$, with no assumption
that arbitrary functions of the target class restrict to fields
of the source class. Write
\[
 v_n=\frac n{R_{n-1}},\qquad
 \Le_n(M)=\min_{0\le i\le n}M_i v_n^{n-i}\quad(n\ge1),
 \qquad\Le_0(M)=1 .
\]
The number $v_n$ is not truncated at $\mu_n$. We use the two
conditions
\begin{align}
 &\forall b\ge1\ \exists H,C\ge1\quad
 b^nP_n\le C H^i M_i v_n^{n-i}
                         &&(0\le i\le n,\ n\ge1),\tag{R}\label{eq:R}\\
 &\exists D\ge1\ \forall u>0\ \exists K\in\N_{\ge1}\quad
 P_n(uR_{Kn})^{n-i}\le D^n M_i n^{n-i}
                         &&(0\le i\le n,\ n\ge1).\tag{B}\label{eq:B}
\end{align}

\begin{theorem}[Two numerical tests]\label{thm:mixed}
For the Roumieu type the following are equivalent.
\begin{enumerate}
\item There is a continuous linear extension from
$\E^{\{P\}}(A)$ to $\E^{\{M\}}(\R^d)$ for every $d$ and $A$.
\item There is such an extension at the origin of the line.
\item Condition \eqref{eq:R} holds.
\end{enumerate}
For the Beurling type the same equivalence holds with
\eqref{eq:B}. In each case \textup{(ii)} can be weakened to
simultaneous upper bounds on representatives majorizing the
positive coordinate jets on a half interval, as specified in
Section~\ref{sec:necessary}.
\end{theorem}

Write $P\subexp V$ if $P_n\le C^{n+1}V_n$ for some $C>0$,
and $P\subsmall V$ if $(P_n/V_n)^{1/n}\to0$. In both tests
$P\subexp\Le(M)$ is necessary. This last comparison occurs
already for realization at one point without a common operator,
in the mixed Borel problem of Schmets and Valdivia \cite{SV}
and in the study of maximal sequences by Schindl \cite{Schindl}.
See also \cite{CC,RS} and \cite[Section 10]{Survey}. For fixed
scales and a sharp comparison with the descendant see
\emph{From the Borel map to Whitney extension on closed sets},
Theorems~1.3 and~2.1. Here one operator must work at all scales.
In \eqref{eq:R} we need a gain at $i=o(n)$, while in \eqref{eq:B}
a fixed change of index can reduce $R_{Kn}$.
Section~\ref{sec:examples} separates the tests.

\subsection{Further results and outline}

Section~\ref{sec:elementary} gives the estimates used throughout.
Sections~\ref{sec:necessary} and~\ref{sec:suff} prove the point
part of Theorem~\ref{thm:mixed}. Sections~\ref{sec:matrix}
and~\ref{sec:glue} pass from the line to closed sets, simultaneously
for countably many estimates. The construction uses the same
one-dimensional functions at every anchor and a single partition.
In particular, imposing several target bounds never calls for a
different operator for each one.

The main new implication in Theorem~\ref{thm:main} is
\textup{(ii)}$\Rightarrow$\textup{(iii)}. In
Sections~\ref{sec:ball} and~\ref{sec:endpoint} we use a nearest
point to the centre of an exterior ball. Each real exponential
on the negative half-line admits many continuations, but the
rule in \eqref{eq:selector} produces one common output. We first
force \eqref{eq:strong} and then, in the Roumieu case, obtain a
fixed gain at every dilation of the associated function.
Corollary~\ref{cor:countable} reduces the test to countably
many specified inputs.

Sections~\ref{sec:order} and~\ref{sec:ordered} return to
complemented ideals for families of weights. At one point a pair
of linear estimates on realizable jets imposes an integral
inequality between two weights. Its proof uses cancellations
between different frequencies. The last two sections give
applications and limits of the results.

\section{Spaces, estimates and positive rays}\label{sec:spaces}

All spaces can be taken over the reals. Complex-linear extensions
are obtained by complexification. The tests below only use real
data. We use the maximum norm on Euclidean space and include
zero in $\N$.

For a positive sequence $p=(p_j)_{j\ge0}$ let $\J[p;A]$
consist of the fields of continuous functions
$F=(F^\alpha)_{\alpha\in\N^d}$ on $A$ with the following bounds
for some $B$. Write $j=|\alpha|$ and
$T_a^m F(x)=\sum_{|\beta|\le m}F^\beta(a)(x-a)^\beta/\beta!$.
For $a,b\in A$ we require
\begin{align}
 |F^\alpha(a)|&\le Bp_j,\label{eq:value}\\
 |F^\alpha(b)-D^\alpha T_a^{k-1}F(b)|
       &\le Bp_k\,\frac{\maxnorm{b-a}^{k-j}}{(k-j)!}
                              \quad(k>j).\label{eq:jet}
\end{align}
The norm is the least $B$. Taking an extra order gives the
usual smooth Whitney conditions. At the origin of the line we
write $\Lambda[p]$ for this weighted sequence space. The
corresponding norm of a smooth function $f$ on a compact set
$L$ uses only \eqref{eq:value} for the derivatives. In particular
\[
        \|f\|_{M,h,L}=\sup_{\alpha,x\in L}
                 \frac{|D^\alpha f(x)|}{h^{|\alpha|} M_{|\alpha|}} .
\]
We use the same notation with $L=\R^d$ for a global bound,
possibly infinite. On a segment or a closed interval, smoothness
up to the endpoints, with one-sided derivatives, suffices.

On each compact part of $A$ take the locally convex inductive
limit of the steps $p_j=h^jP_j$ as $h\to\infty$ for
$\E^{\{P\}}$, and the projective limit as $h\downarrow0$ for
$\E^{(P)}$. Take the projective limit over the compact parts.
For smooth functions on the whole space use compact cubes and
the derivative bounds. The restriction to a closed set is
continuous for the same source and target, by Taylor's formula
on the convex hull, with a factor $d^k$ allowed at order $k$.
Here and below restricting functions to a closed set means
taking all their derivatives there.

More generally the source can be a countable family of positive
normalized sequences, and the target a countable family of
weights. In a Roumieu union assume that the family is increasing
term by term, and take the inductive limit over members and
scales on each compact set. In a Beurling intersection take all
members and scales as seminorms. They need not be ordered.
A \emph{source step} $p$ then includes finite minima of scaled
sequences in the intersection case, since \eqref{eq:value}
and \eqref{eq:jet} with the minimum express the maximum of the
respective norms. The term \emph{target step} denotes a pair
$(M,h)$ from the target family and $h>0$. Countable cofinal
choices of all scales will always do.

\begin{lemma}[Extracting an estimate]\label{lem:steps}
For a bounded set of functions in a Roumieu class, the
derivatives on any fixed compact cube are bounded uniformly
in one target step. For a positively homogeneous map sending
bounded sets to bounded sets from a Beurling class to a
Beurling class, each target seminorm of the image is bounded
by a constant times a finite maximum of source seminorms.
These facts apply also to spaces of jets.
\end{lemma}
\begin{proof}
For the first assertion take increasing steps and suppose there
is no such bound. For each $l$ choose an element of the set and
one derivative evaluation with absolute value, divided by the
$l$th step bound at that order, greater than $l$. The supremum
of the resulting normalized evaluations is a continuous seminorm.
On each fixed step the tail is bounded by its norm and only
finitely many individual evaluations precede it. This contradicts
boundedness. For jets one may also select normalized remainders.
For the second assertion enumerate the source seminorms using
a compact exhaustion. If the assertion fails, by positive
rescaling one can find inputs with the first $l$ seminorms at
most one, and the given output seminorm greater than $l$.
These inputs form a bounded set.
\end{proof}

In the applications the map may be defined only on rays through
specified test elements. The same proofs apply if it sends
bounded subsets of these rays to bounded sets and respects
positive rescaling. In the Roumieu case we apply the first
assertion to the image of a bounded part of a fixed input step.
We also use this observation when only the output values at a
sequence of test frequencies matter.

\begin{remark}\label{rem:terminology}
We call a sequence of smooth functions $g_n$ \emph{columns} if
$g_n^{(i)}(0)=\mathbf1_{\{i=n\}}$. A continuous linear extension
on the line at one point gives columns. For a Roumieu source and
target, each source step $p$ gives some target step $(M,h)$ and
a constant $B$ with
\begin{equation}\label{eq:column}
             p_n\,|g_n^{(j)}(x)|\le B h^j M_j
                \qquad(n,j\ge0,\ |x|\le1).
\end{equation}
For two Beurling spaces, each target step gives some source
step in this estimate. Both assertions follow by applying
Lemma~\ref{lem:steps} to the positive coordinate rays. We
will reconstruct operators from the estimates themselves.
\end{remark}

\section{Propagation and the associated function}\label{sec:elementary}

We record three elementary estimates, keeping absolute constants
because the weights will sometimes change with the column.

\subsection{Propagation in one direction}

\begin{lemma}\label{lem:bang}
Suppose $|f^{(j)}|\le B h^j M_j$ on $[0,x]$ and all the
derivatives at zero, including the value, are nonpositive. Then
\begin{equation}\label{eq:bang}
 4hx<R_m\quad\Longrightarrow\quad
             f^{(j)}(x)\le B\,2^{j-m}h^j M_j\qquad(j\ge0).
\end{equation}
For zero initial data the absolute value satisfies the same bound.
\end{lemma}
\begin{proof}
This is a one-sided version of Bang's argument
\cite{Bang,Survey}. Divide the $j$th derivative by $B(2h)^j M_j$
and denote the result by $u_j$. We can suppose $B>0$.
Then $|u_j|\le2^{-j}$ and $u_j'=2h\mu_{j+1}u_{j+1}$.
If all $u_j$ are at most $2^{-l}$ at a given point, they remain
at most $2^{1-l}$ for a distance $1/(4h\mu_l)$ to its right
within the interval. The assertion holds first for $j\ge l-1$.
Descend in $j$, using the bound just established for $u_{j+1}$
to bound the increase of $u_j$ by $2^{-l}$.

Choose $p>m$ such that $\sum_{l=m+1}^p1/\mu_l\ge4hx$. Start
at zero with the upper bound $2^{-p}$ and perform the steps in
order $p,p-1,\ldots,m+1$, stopping at $x$. For zero initial
data one may also apply the argument to $-f$.
\end{proof}

\begin{lemma}[Reading one derivative]\label{lem:read}
Suppose $|f^{(j)}|\le B h^j M_j$ on $[0,x]$,
$f^{(j)}(0)\ge0$ for all $j$, and $f^{(n)}(0)\ge p\ge0$,
$n\ge1$. If $m\ge n$ and $4hx<R_m$, then
$T(y)=p y^n/n!$ satisfies $|T^{(j)}|\le 3B h^j M_j$ there,
and for $0\le i\le n$,
\begin{equation}\label{eq:read}
        p\,\frac{x^{n-i}}{(n-i)!}\le
                   f^{(i)}(x)+4B\,2^{i-m} h^i M_i .
\end{equation}
In particular, if the original derivative estimates and signs
hold with $x=R_{n-1}/(16h)$, then
\begin{equation}\label{eq:optimal}
                         p\le 3B(16h)^n\Le_n(M).
\end{equation}
\end{lemma}
\begin{proof}
Set $D=\max_{0\le i\le n} T^{(i)}(x)/(h^i M_i)$. This bounds
all normalized derivatives of $T$ on $[0,x]$. Apply
Lemma~\ref{lem:bang} to $T-f$ with constant $D+B$, first with
terminal index $n$. For $i<n$ the defining ratios of $D$ are
at most $B+(D+B)/2$. For $i=n$ use the bound at zero. Thus
$D\le3B$. Applying the lemma with terminal index $m$ proves
\eqref{eq:read}.

For \eqref{eq:optimal} write $R=R_{n-1}$. If $R_n>R/2$,
use the estimate for $T^{(i)}(x)$ and $(n-i)!\le n^{n-i}$
for each $i$. Otherwise $\mu_n\le2/R$ and the estimate at
zero suffices since $M_n/M_i\le(2/R)^{n-i}$.
\end{proof}

In particular \eqref{eq:column} on $[0,1]$ implies
$p_n\le C(16h)^n\Le_n(M)$, on adjusting $C$ for finitely many
indices. The same conclusion holds with nonnegative majorization
in place of equality of jets.

\subsection{The integral of the associated function}

We use the notation
\[
   \Om_M(t)=\sup_{j\ge0}\log\frac{t^j}{M_j},\qquad
   \kap_M(t)=\int_1^\infty \Om_M(tu)\,\frac{\dd u}{u^2},
   \qquad z_M(t)=\kap_M(t)-\Om_M(t)\quad(t>0).
\]
With $\beta(y)=y$ for $0<y\le1$ and $\beta(y)=1+\log y$
for $y\ge1$, one has
\begin{equation}\label{eq:integral}
 \Om_M(t)=\sum_j\log^+(t/\mu_j),\quad
 \kap_M(t)=\sum_j\beta(t/\mu_j),\quad
 z_M(t)=\sum_j\min(1,t/\mu_j).
\end{equation}
Here and in sums over quotients the index starts at one.
The first equality follows by taking the product through the
last quotient below $t$, with ties immaterial. Integration
term by term gives the others. In particular $z_M(t)\to\infty$,
$z_M(t)=o(t)$ and
\begin{equation}\label{eq:z}
             z_M(t)\le m+tR_m\qquad(m\ge0).
\end{equation}
The little-oh assertion follows by first fixing $m$ and then
letting it tend to infinity. Since $\beta(e^s)$ is convex with
derivative $\min(1,e^s)$, for $J\ge1$
\begin{equation}\label{eq:dilation}
        \kap_M(Jt)\ge\kap_M(t)+(\log J) z_M(t).
\end{equation}
Termwise $V\le U$ implies $\Om_U\le\Om_V$ and
$\kap_U\le\kap_V$ by the definitions. There is no need to
order the quotients of $V$ and $U$.

\begin{lemma}\label{lem:dual}
For $n\ge1$ and $v=\min(\mu_n,v_n)$,
\[
 e^{-2n}\Le_n(M)\le v^n e^{-\kap_M(v)}
       \le \sup_{t>0} t^n e^{-\kap_M(t)}\le \Le_n(M).
\]
For $n=0$ the supremum is one.
\end{lemma}
\begin{proof}
For $t\ge\mu_n$ the first $n$ terms of $\kap_M(t)$ already
account for the increase of $n\log t$. For $t\le\mu_n$ and
$i\le n$ we have
$\kap_M(t)\ge i\log t-\log M_i+tR_{n-1}$. For $i=n$ this
uses $\log(t/\mu_n)\le0$. Maximizing
$t^{n-i}\exp(-tR_{n-1})$ gives the upper bound.
At $v$ we have $v^n e^{-\Om_M(v)}=\Le_n(M)$, since both
minima equal $M_n$ if $v_n>\mu_n$. Also
$z_M(v)\le n-1+vR_{n-1}\le2n$. Finally $\kap_M(t)=tR_0$
for $0<t\le\mu_1$.
\end{proof}

\subsection{A product bound}

Put
\[
          D_j(t;M)=\prod_{i=1}^j\max(t,\mu_i)
                    =\max_{0\le i\le j}t^i M_j/M_i .
\]
The empty product is one. We suppress $M$ when it is clear.
Then
\begin{equation}\label{eq:product}
  t^i D_{j-i}(t)\le D_i(t)D_{j-i}(t)\le D_j(t)
                  \le e^{\Om_M(t)}M_j .
\end{equation}
In particular, if $X t^i\le C H^i M_i$ for every $i\ge0$
and $H\ge1$, then $X D_j(t)\le C H^j M_j$.

For $t=v_n$ we will also use
\begin{equation}\label{eq:suffix}
              M_n v_n^k\le e^n M_{n+k}\qquad(k\ge0).
\end{equation}
Indeed $l/\mu_{n+l}\le R_n$ for $l>0$, so that the ratio of
the two sides without $e^n$ is at most $n^k/k!\le e^n$.

\section{Necessary conditions from positive coordinate jets}\label{sec:necessary}

Suppose that $f_n$ are smooth on $[0,1]$ and
\begin{equation}\label{eq:rays}
   f_n^{(i)}(0)\ge P_n\mathbf1_{\{i=n\}}
                       \qquad(n\ge1,\ i\ge0).
\end{equation}
We require the same functions in every estimate below. For
Roumieu assume that for every $b\ge1$ there are $H,C\ge1$ with
\begin{equation}\label{eq:Rrays}
          |f_n^{(j)}|\le C b^{-n}H^j M_j .
\end{equation}
For Beurling assume that for every $h>0$ there is $b\ge1$ with
\begin{equation}\label{eq:Brays}
          |f_n^{(j)}|\le b^n h^j M_j .
\end{equation}
Both hold for $f_n=P_n g_n$ in the respective cases of
Remark~\ref{rem:terminology}, with the constant absorbed into
$b^n$ in \eqref{eq:Brays}. We prove that the respective tests
\eqref{eq:R} and \eqref{eq:B} follow.

\subsection{Beurling estimates}

Take $a\ge1$ in \eqref{eq:Brays} for $h=1$. Given $u>0$, now
take $b$ for $h=1/(8u)$. Choose an integer $K\ge1$ so large
that $u R_K\le1$ and $2^K\ge8 b\max(1,h)$. For $n\ge1$
apply \eqref{eq:read} at $x=uR_{Kn}$, with $m=Kn$ and the
second estimate. Use the first estimate just for $f_n^{(i)}(x)$.
This gives, for $i\le n$,
\[
     P_n\frac{x^{n-i}}{(n-i)!}
      \le\big(a^n+4b^n2^{i-Kn}h^i\big)M_i\le (2a)^n M_i .
\]
We obtain \eqref{eq:B} with $D=2a$ independent of $u$.

\subsection{Roumieu estimates}

Use \eqref{eq:Rrays} at $b=1$ to obtain the fixed bound
$B h^j M_j$, with $B,h\ge1$. Fix the desired $b\ge1$ in
\eqref{eq:R}. Put
\[
 g_0=\max(16h,R_0),\qquad
 K\ge2,\quad 2^K\ge b g_0,\qquad D>4bh ,
\]
with $K,D$ integers. Choose $g\ge g_0$ so large that
$g^{1/D}\ge 4b(4Kh)^2$. Only now use \eqref{eq:Rrays}
again, at $bg$, obtaining $C,H$. Fix $n\ge1$ and write
$R=R_{n-1}$, $v=n/R$. For $u=g_0$ or $u=g$ we have
\[
 P_n\le u^{n-i}v^{n-i}
             P_n\,\frac{(R/u)^{n-i}}{(n-i)!}.
\]
Consequently, if the last monomial with coefficient $P_n$
is bounded by $C(bg)^{-n}H^i M_i+E$, it suffices to bound
$b^n u^{n-i}E/M_i$ by a constant times a fixed exponential
in $i$.

\emph{A long tail.}
If $R_{Kn}\ge R/2$, apply Lemma~\ref{lem:read} with $u=g_0$,
$x=R/u$, $m=Kn$ and the fixed bound. We can take
$E=4B\,2^{i-Kn} h^i M_i$. Its cost is at most
$4B(2h/g_0)^i$ by the choice of $K$.

\emph{A small quotient.}
If $\mu_n\le 4v/D$, the estimate at zero gives directly
\[
 b^nP_n\le B(bh)^n M_i(4v/D)^{n-i}
                       \le B(bh)^i M_i v^{n-i}.
\]

\emph{A short Taylor expansion.}
In the remaining case put $j=n+\lfloor n/D\rfloor$.
Then $\mu_j\le 4Kv$. Indeed, the reciprocal quotients from
$n$ through $j-1$ cost at most $(n/D)/\mu_n<R/4$.
Those from $j$ through $Kn$ therefore cost more than $R/4$,
and each is at most $1/\mu_j$.

Set $u=g$. Taylor's formula for $f_n^{(i)}$ at $x=R/g$ gives
\[
 P_n\frac{x^{n-i}}{(n-i)!}
       \le C(bg)^{-n}H^i M_i+B h^j M_j\frac{x^{j-i}}{(j-i)!}.
\]
Here \eqref{eq:rays} keeps all the other initial terms
nonnegative. If $j=n$ the last term alone suffices by the
estimate at zero. Using $M_j/M_i\le(4Kv)^{j-i}$, the cost
of the last term is at most
\[
 B b^n(4Kh)^j g^{-(j-n)}\frac{n^{j-i}}{(j-i)!}
         \le B g\left(\frac{4b(4Kh)^2}{g^{1/D}}\right)^n
         \le B g .
\]
This proves \eqref{eq:R}. In particular the second derivative
scale $H$, which may grow arbitrarily fast with $bg$, never
enters the choice of the Taylor order or the radius.

\section{One family of columns for all scales}\label{sec:suff}

Here we construct the operators on the line. The cutoffs have
a second use later, when only the jets of actual test functions
are available.

\subsection{A cutoff and a common reserve}

Let $r>0$, $\delta_i>0$ and $\sum_{i\ge1}\delta_i\le D r$,
where $D>0$. There is a smooth $\chi$ between zero and one,
equal to one for $|x|\le r/4$ and zero for $|x|\ge r$, with
\begin{equation}\label{eq:cutoff}
       \|\chi^{(j)}\|_\infty
                  \le(16D)^j\prod_{i=1}^j\frac1{\delta_i}.
\end{equation}
Indeed convolve the indicator of $[-r/2,r/2]$ with the
probability laws of independent centred uniforms of lengths
$\delta_i/(8D)$. The series of the variables converges
absolutely and has absolute value at most $r/16$. Differentiating
the first $j$ factors once each gives signed measures whose
total variations give \eqref{eq:cutoff}. The following factor
convolved with the indicator is continuous. This proves the
classical derivative estimates at every order, for instance by
taking distributional derivatives.

For any countable family $\wtM=(M^k)_{k\ge1}$ of weights we
can choose positive lengths $\ell_i$ with
\begin{equation}\label{eq:reserve}
             \sum_i\ell_i\le1,\qquad
             1/\ell_i=o(\mu_i^k)\quad\text{for every }k .
\end{equation}
Take the sum with coefficients $2^{-k}$ of the lists
\[
       \frac{\sqrt{R_{i-1}(M^k)}-\sqrt{R_i(M^k)}}
            {\sqrt{R_0(M^k)}} .
\]
Each list sums to one and its product with $\mu_i^k$ tends to
infinity. In particular, adding $r\ell_i$ to each $\delta_i$
in \eqref{eq:cutoff} increases $D$ by just one and makes $\chi$
a member of every $\E^{(M^k)}$. To check this, for any
$\epsilon>0$ the reciprocal lengths are eventually bounded by
$\epsilon\mu_i^k$, and the first finitely many factors cost a
constant. We can thus use a fixed cutoff supported in any
prescribed neighbourhood of the origin and equal to one on a
smaller neighbourhood. Products of such cutoffs work in any
dimension, since $M_i M_j\le M_{i+j}$. The same inequality
and the product rule add the two derivative scales when two
functions are multiplied.

\subsection{The cost of a monomial}

Set $t=n/r$ for $n\ge1$ and take $g_n(x)=\chi(x)x^n/n!$.
Suppose the length list satisfies
\begin{equation}\label{eq:list}
       \prod_{i=1}^j\frac1{\delta_i}\le
                     A^n\epsilon^j D_j(t;M),\qquad
                    0<\epsilon\le1,\quad A\ge1 .
\end{equation}
Then
\begin{equation}\label{eq:production}
     \|g_n^{(j)}\|_\infty\le
       (e A/\epsilon)^n t^{-n}
             ((1+16D)\epsilon)^j D_j(t;M).
\end{equation}
In fact, for $i\le n$ the $i$th derivative of the monomial on
the support is bounded by $e^n t^{i-n}$, since
$n^{n-i}/(n-i)!\le e^n$. Replace $t^i$ by
$\epsilon^{-n}(\epsilon t)^i$ in this upper bound. Apply
Leibniz's rule and \eqref{eq:product} to obtain
\eqref{eq:production}. The derivatives at zero are the
required coordinate jet. Use $g_0=1$.

\subsection{Roumieu columns}

Choose once and for all
\[
          r=R_{n-1},\qquad t=v_n,\qquad
                 \delta_i=1/\max(t,\mu_i).
\]
The first $n$ lengths sum to at most $r$ and the rest to at
most $R_n$. Thus \eqref{eq:production} holds with
$D=2$, $A=\epsilon=1$.
Under \eqref{eq:R} we have for each $b\ge1$ and its $C,H$,
\[
            b^n P_n v_n^{-n} D_j(v_n;M)
                       \le C e^n H^j M_j .
\]
Indeed for the maximum defining $D_j$ use \eqref{eq:R} for
indices $i\le n$ and the estimate at $i=n$ followed by
\eqref{eq:suffix} for $i>n$. Use $e^2 b$ in place of $b$.
It follows that for every $b>0$ there are $C',H'$ with
\begin{equation}\label{eq:realR}
       b^n P_n\|g_n^{(j)}\|_\infty\le C'(H')^j M_j
                             \qquad(n,j\ge0).
\end{equation}

For later use, one can perform a single construction of a
representative of the $n$th coordinate jet at any given step
$(M,b)$, in the common class
$\common=\bigcap_k\E^{(M^k)}(\R)$. Add the reserve in
\eqref{eq:reserve} and use the preceding calculation with
$P_n=\Le_n(M)$ at $b=H=C=1$. It gives cost
$e^{2n}49^j M_j/\Le_n(M)$. Apply this to the weight
$((b/49)^i M_i)_i$, for which both $v_n$ and the quotients
are multiplied by $b/49$. Thus, with $D_*=49e^2$, we obtain
\begin{equation}\label{eq:core}
    \exists f\in\common\quad
    f^{(i)}(0)=\mathbf1_{\{i=n\}},\qquad
    \|f\|_{M,b,\R}\le
                    \frac1{(b/D_*)^n\Le_n(M)} .
\end{equation}
Membership in $\common$ follows also directly from
\eqref{eq:production}, since for each of its weights the
fixed list satisfies \eqref{eq:list} for every $\epsilon$,
with $A$ allowed to depend on $n$. The constant function
handles $n=0$.

\subsection{Beurling columns}

Assume \eqref{eq:B}. Take the largest $r_n>0$ such that
\[
          P_n(r_n/n)^{n-i}\le D^n M_i\qquad(0\le i\le n).
\]
This exists since $P_n\le D^n M_n$, and $r_n\ge n/\mu_n$
by log-convexity. The index $i=0$ bounds $r_n$ from above.
With $t_n=n/r_n$ we have
\begin{equation}\label{eq:radius}
 P_n t_n^{-n}D_j(t_n;M)\le D^n M_j,\qquad
          \lim_{K\to\infty}\sup_n R_{Kn}/r_n=0 .
\end{equation}
For $i>n$ in the maximum use $t_n\le\mu_n$. The limit is
precisely the assertion that for every $u>0$ some $K$ makes
$uR_{Kn}$ admissible for every $n$. It also gives
$\sup_n R_n/r_n<\infty$, by bounding $R_n-R_{Kn}$ by
$Kn/\mu_n$ for one such $K$.

For this $n$ take
\[
       \delta_i=
       \begin{cases}
           r_n/n,&i\le n,\\
           \sqrt{r_n}\,(\sqrt{R_{i-1}}-\sqrt{R_i}),&i>n .
       \end{cases}
\]
Their sum is $r_n+\sqrt{r_n R_n}\le D' r_n$ with fixed $D'$.
For $i>n$ the reciprocal length divided by $\mu_i$ is
$(\sqrt{R_{i-1}}+\sqrt{R_i})/\sqrt{r_n}$. It is bounded, and
is uniformly small when $i>Kn$ and $K$ is large. Thus for each
$0<\epsilon\le1$, \eqref{eq:list} holds at $t_n$ with
$A=A_\epsilon$ independent of $n$. Indeed only the first $Kn$
factors can cost more than $\epsilon\max(t_n,\mu_i)$, and the
ratio for each is bounded by a constant depending on $\epsilon$.
Apply \eqref{eq:production} with $D'$ and \eqref{eq:radius}.
For every $h>0$ there is $b\ge1$ such that
\begin{equation}\label{eq:realB}
          P_n\|g_n^{(j)}\|_\infty\le b^n h^j M_j
                                    \qquad(n,j\ge0).
\end{equation}

\subsection{Summation and the two changes of type}

The operator on the line in both cases is
\[
                             a\longmapsto\sum_{n\ge0}a_n g_n .
\]
In \eqref{eq:realR} take $b$ twice the scale of the input.
In \eqref{eq:realB} use input scale $1/(2b)$. The resulting
factor $2^{-n}$ gives absolute uniform convergence for each
derivative, continuity in the prescribed topologies and the
correct jet. This finishes the point problem for the two
equal types.

\begin{corollary}\label{cor:mixedtypes}
At a point, continuous linear extension from $\{P\}$ to $(M)$
is equivalent to $P\subsmall\Le(M)$, and from $(P)$ to $\{M\}$
to $P\subexp\Le(M)$. Both characterizations hold also for
extension on all closed sets.
\end{corollary}
\begin{proof}
In the first case \eqref{eq:column} holds at any pair of steps.
Use \eqref{eq:optimal} with arbitrarily small $h$. Conversely
choose $b_n\downarrow0$ so slowly that
$(P_n/\Le_n(M))^{1/n}/b_n\to0$. Use \eqref{eq:core} with
$b=b_n$ in the common class $\E^{(M)}$. Each fixed column
has bounds at every output step, and for the tail the estimate
in \eqref{eq:core} suffices for any pair of steps.

In the second case a continuous linear operator from the
Fr\'echet space of Beurling sequences has one estimate on
$[-1,1]$ from a single source step to a single target step.
Indeed the closed sets where the derivative bounds with integer
scale and integer prefactor hold cover the domain. Baire's
theorem gives one with interior. Subtract two inputs and rescale.
Then apply \eqref{eq:optimal}. Conversely a fixed scale in
\eqref{eq:core} suffices by taking the input scale small.
The closed-set assertion will follow from
Theorem~\ref{thm:transfer}.
\end{proof}

\section{A numerical test for countable families}\label{sec:matrix}

We use the families of Section~\ref{sec:spaces}. The source
and target can have different types. The following theorem
contains the remaining step of Theorem~\ref{thm:mixed}.

\begin{theorem}[Transfer from one point]\label{thm:transfer}
The following conditions are equivalent.
\begin{enumerate}
\item There is a continuous linear extension at the origin of
the real line into the target class on the line.
\item There are smooth functions $g_n$, $n\ge1$, on $[-1,1]$
such that $g_n^{(i)}(0)\ge\mathbf1_{\{i=n\}}$ for all $i$,
satisfying \eqref{eq:column} for a list of pairs of steps
as in Table~\ref{tab:pairs}.
\item There is a list as in Table~\ref{tab:pairs} with constants
$B_l>0$ satisfying the numerical condition
\eqref{eq:envelope} below.
\item For every dimension and every closed set there is a
continuous linear extension from the indicated jet space to
the indicated function space.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\hline
Source & Target & Pairs to include\\
\hline
Roumieu & Roumieu & For each source step, some target step\\
Beurling & Beurling & For each target step, some source step\\
Roumieu & Beurling & Every pair of steps\\
Beurling & Roumieu & One pair of steps\\
\hline
\end{tabular}
\caption{Each row refers to one fixed family of functions.
Countable cofinal steps suffice. A bound at a larger source
step or a smaller target step is allowed.}\label{tab:pairs}
\end{table}

We write the pairs as $(p^l,M^l,h_l)$, repeating weights as
needed. For each $n\ge1$ put
\[
 X_{n,j}=\inf_l\frac{B_l h_l^j M^l_j}{p^l_n},\qquad
 V^n=\Lc(X_{n,\cdot}).
\]
Here $\Lc$ denotes the greatest log-convex minorant, given by
$V^n_j=\sup_{t>0} t^j e^{-\Om_{X_{n,\cdot}}(t)}$, with the
same supremum definition of $\Om$ as before, allowing $+\infty$.
We require
\begin{equation}\label{eq:envelope}
 V^n_0>0,\qquad U^n=V^n/V^n_0\ \text{is a weight},\qquad
             1\le C^n V^n_0\Le_n(U^n)\quad(n\ge1)
\end{equation}
for one $C\ge1$ independent of $n$. All quantities here are
numerical. In particular one may equivalently require a choice
of $C$ and $t_n>0$ such that
\begin{equation}\label{eq:envelopeint}
 \int_1^\infty
  \sup_l\left\{\Om_{M^l}(t_n u/h_l)+\log(p^l_n/B_l)\right\}
                       \frac{\dd u}{u^2}\le n\log(Ct_n)
                                  \qquad(n\ge1).
\end{equation}
To see this, the expression under the supremum gives, on taking
that supremum, $\Om_{X_{n,\cdot}}(t_nu)$. Finiteness of the
integral forces this nondecreasing associated function to be
finite everywhere. It is bounded below by a constant. Hence
$V^n$ is positive with roots tending to infinity and
$\Om_{V^n}=\Om_{X_{n,\cdot}}$, by the defining supremum and
$V^n\le X_{n,\cdot}$. By \eqref{eq:integral} the normalized
sequence is nonquasianalytic. The integral is
$\kap_{U^n}(t_n)-\log V^n_0$. Apply Lemma~\ref{lem:dual}.
Conversely \eqref{eq:envelope} implies finiteness of the
associated function, and the same lemma provides the $t_n$
after increasing $C$.

\subsection{A global interpolation estimate}

Suppose $f$ is smooth, nonzero and compactly supported on the
line and $\|f^{(j)}\|_\infty\le X_j$. If $V=\Lc(X)$, then
\begin{equation}\label{eq:interpolate}
              \|f^{(j)}\|_\infty\le 2(2e^2)^j V_j .
\end{equation}
Indeed Taylor expansion from just outside the support to a point
with nonzero value shows $X_j\ge c j!/D^j$ with some $c,D>0$.
The upper envelope of $i\log t-\log X_i$ is locally finite and
piecewise affine in $\log t$. For $j>0$ the maximum defining
$V_j$ is attained. Active indices there bracket $j$, by the two
one-sided slopes. Thus either $V_j=X_j$ or
$V_j=X_a^{1-b/m}X_{a+m}^{b/m}$ with $j=a+b$ and $0<b<m$.
Also $V_0=X_0$.

Normalize $f^{(a)}$ in argument and amplitude to a function
$g$ bounded by one with $m$th derivative bounded by one.
Let $P(z)$ be its Taylor polynomial of degree $m-1$ at a
real point $x$, evaluated at $x+mz/(2e)$. Then $|P|\le2$
on $[-1,1]$ by the remainder bound. For complex $z$ choose
$0<|w|\le1$ with $2z=w+w^{-1}$. Applying the maximum principle
to $w^m P((w+w^{-1})/2)$ gives
\[
 |P(z)|\le2(|z|+\sqrt{1+|z|^2})^m\le2e^{m|z|}.
\]
Cauchy's estimate at radius $b/m$ yields
$|g^{(b)}(x)|\le2(2e^2)^b$. Undoing the scaling proves
\eqref{eq:interpolate}.

\subsection{Proof of the column criterion}

Assertion \textup{(i)} implies \textup{(ii)} by
Lemma~\ref{lem:steps}, with the Baire argument of
Corollary~\ref{cor:mixedtypes} for the last row of the table.
The domain there is the complete metrizable intersection of
the sequence steps. In fact, positive homogeneity and preservation
of bounded sets on the coordinate rays suffice even in that row.
If no pair worked, for each $l$ choose one input on a ray with
the first $l$ source seminorms at most one, and output norm
greater than $l$ in the $l$th increasing target step. These
inputs form a bounded set, in contradiction to
Lemma~\ref{lem:steps}.

To prove \textup{(ii)}$\Rightarrow$\textup{(iii)}, multiply by
a fixed cutoff from \eqref{eq:reserve} supported in $(-1,1)$
and equal to one near zero. The new $B_l$ can absorb its
prefactors and the derivative scales can be doubled.
For a Beurling target, start with estimates at half the
requested scale. In the Roumieu case the output scale is free.
We now have $\|g_n^{(j)}\|_\infty\le X_{n,j}$. By
\eqref{eq:interpolate} these bounds hold with
$2(2e^2)^j V^n_j$ in place of $X_{n,j}$, with all entries
of $V^n$ positive. The normalized sequence $U^n$ satisfies
\eqref{eq:tail}. Otherwise the finite propagation proof of
Lemma~\ref{lem:bang} applied from a point left of the support
with all terminal indices would force $g_n=0$. Use
\eqref{eq:optimal} on the whole half-line with $B=2V^n_0$ and
$h=2e^2$. This proves \eqref{eq:envelope}.

Conversely \eqref{eq:envelope} yields \emph{exact} columns on
the whole line. Apply \eqref{eq:core} with weight $U^n$ at
scale $1$, or use the unpadded monomial construction, to get
\[
       \|g_n^{(j)}\|_\infty
            \le D_*^n U^n_j/\Le_n(U^n)
            \le (CD_*)^n V^n_j .
\]
Thus \eqref{eq:column} holds on the line with an extra factor
$(CD_*)^n$. This can be absorbed by enlarging the requested
source step beforehand in a Roumieu union, and by decreasing
the resulting source step in a Beurling intersection. The
case $n=0$ is covered by $g_0=1$, increasing $B_l$ if needed.
The columns give \textup{(i)} by summation with one further
factor $2^n$ absorbed in the same manner. They will give
\textup{(iv)} by the construction in the next section. Finally
\textup{(iv)} includes \textup{(i)}.

\begin{remark}\label{rem:schedule}
When using a Beurling target, we can arrange the list of actual
column estimates so that it still covers the table when $h_l$
is multiplied by $C_0\,2^l$, for any fixed $C_0$ chosen in
advance. Simply request smaller steps one by one. For a
Roumieu target such increases are harmless. We may also impose
any fixed extra factor $L^n$ on the left of \eqref{eq:column}
by the change of input steps just described. These changes
do not change the columns.
\end{remark}

\section{From the line to a closed set}\label{sec:glue}

We finish Theorem~\ref{thm:transfer}. A potential difficulty
is that the useful Taylor degree at a given distance can depend
strongly on the weight and on the requested scale. We use
Taylor polynomials only in the estimates. The operator itself
will average smooth functions with prescribed jets at the
anchors.

\subsection{Realizing the jet at an anchor}

Fix $d$ and take the whole-line columns obtained above. As in
Remark~\ref{rem:schedule}, take the estimates, indexed by $l$,
in the form
\begin{equation}\label{eq:padded}
      (32ed)^k p_k\|g_k^{(j)}\|_\infty\le B h^j M_j .
\end{equation}
Here we have suppressed the index of $p,M,h,B$, and take
$B\ge1$. We work with a field $F$ of norm at most one for
this $p$ on the relevant part of $A$.

For $a\in A$ define $G_a$ as follows. Start with $F^0(a)$.
For each $\beta$ of order $k\ge1$, list its coordinate indices
with repetitions as $i_1,\ldots,i_k$. In place of the
$\beta$th Taylor term add
\[
 F^\beta(a)\frac{k^k}{\beta!}
    \mathbb E_\epsilon\left[
       \left(\prod_{l=1}^k\epsilon_l\right)
       g_k\left(\frac1k\sum_{l=1}^k
                          \epsilon_l(x_{i_l}-a_{i_l})\right)\right],
\]
where the signs are independent and uniform. Expanding the
$k$th power, each sign must occur once to survive the
expectation. The Taylor jet at $a$ is thus precisely that of
$F^\beta(a)(x-a)^\beta/\beta!$. Each linear form has norm at
most one. Since
$\sum_{|\beta|=k} k^k/\beta!=k^k d^k/k!\le(ed)^k$,
the total contribution of order $k$ to any derivative of
order $j$ is bounded by
\begin{equation}\label{eq:anchor}
                       B\,32^{-k} h^j M_j .
\end{equation}
The series converges with all derivatives, has jet $F(a)$ and
does not depend on which pair is used for the estimates.

\subsection{The scale of the comparison}

Assume $A$ is nonempty and proper. At distance $r>0$ from $A$
put
\[
   H=2^{14} d h,\quad s=Hr,\quad n=n(s)=\min\{m\ge0:R_m<s\},
   \quad t=n/s,\quad D_j=D_j(t;M).
\]
Use $D_j=M_j$ if $n=0$. Put
\[
 Z=\min_{0\le i\le n}M_i t^{-i}\quad(n>0),\qquad
 Z=1\quad(n=0).
\]
Both $n$ and $t$ are nonincreasing in $s$. Write
$d_i(s)=\max(\mu_i,t)$. We have
\begin{align}
  &\sum_{i\ge1}1/d_i(s)\le2s,\qquad j!\le(2s)^j D_j,
                                                   \label{eq:sumcost}\\
  &Z D_j\le e^j M_j,\qquad
       \Le_n(M)\le t^n Z\quad(n>0).                \label{eq:match}
\end{align}
Indeed the first $n$ lengths sum to at most $s$ and the rest to
$R_n$. Hence $i/d_i(s)\le2s$. For $j\le n$ the product formula
for $D_j$ gives $Z D_j\le M_j$. Beyond $n$, the factor at
$n+l$ costs at most $\max(1,n/l)$ relative to $\mu_{n+l}$
since $l/\mu_{n+l}\le R_n<s$. The extra cost is at most
$n^n/n!\le e^n\le e^j$. Finally $s\le R_{n-1}$ when $n>0$.
The first inequality in \eqref{eq:match} charges the loss to
the derivative order, which is useful for preserving decay in $n$.

\begin{lemma}\label{lem:neighbour}
For $a,b\in A$ at distance at most $2r$ from $x$, and
$|\alpha|=j$, one has
\begin{equation}\label{eq:near}
 |D^\alpha(G_a-G_b)(x)|\le C B(2/3)^n Z (2H)^j D_j
\end{equation}
with an absolute constant $C$.
\end{lemma}
\begin{proof}
The case $n=0$ follows from \eqref{eq:anchor}. Suppose $n>0$.
Write $P_a=T_a^{n-1}F$ and $L_a=G_a-P_a$.
On $\maxnorm{y-a}\le2r$ we first prove
\begin{equation}\label{eq:localflat}
               |D^\alpha L_a(y)|\le C B 2^{-n}(2h)^j M_j .
\end{equation}
The terms of orders $k\ge n$ in $G_a$ satisfy this by
\eqref{eq:anchor}. For $1\le k<n$, the function $g_k$ has
bound $B_k h^j M_j$ with $B_k=B/((32ed)^k p_k)$.
On $[-2r,2r]$ the same bound with $3B_k$ applies to
$y^k/k!$ by Lemma~\ref{lem:read} with terminal index $k$,
since $8hr<s\le R_k$. For the negative side use
$(-1)^k g_k(-y)$. The difference is flat at zero. Apply
Lemma~\ref{lem:bang} to this difference on both sides, now
with terminal index $n-1$. It costs at most
$4 B_k\,2^{j-n+1} h^j M_j$. Insert the estimate in the
polarization formula and sum over $k<n$. The constant term
cancels. This proves \eqref{eq:localflat}.

Choose $m\le n$ with $Z=M_m t^{-m}$. For $j\ge m$ we have
$Z D_j\ge M_j$ by the product formula. For $j<m$, the
derivatives of $L_a$ of orders below $m$ vanish at $a$.
Integrate the bound of order $m$ on the segment from $a$ to
$x$. Since $D_j\ge t^j$, this gives
\[
  |D^\alpha L_a(x)|\le
       C B 2^{-n} (2h)^j Z D_j
          \frac{(4dhrt)^{m-j}}{(m-j)!}
    \le C B(2/3)^n(2h)^j Z D_j .
\]
We used $4dhrt=4dhn/H$. This argument only needs vanishing
of the first $m$ orders after \eqref{eq:localflat} is known.

It remains to compare the two polynomials at the same order.
For a polynomial $P$ let
$[P]_{x,r}=\sum_\alpha|D^\alpha P(x)|r^{|\alpha|}/\alpha!$.
The binomial theorem gives
$[P]_{x,r}\le[P]_{b,r+\maxnorm{x-b}}$. By \eqref{eq:jet}
at $b$ and the multinomial formula,
\[
 [P_a-P_b]_{x,r}
 \le p_n\sum_{i=0}^{n-1}
         \frac{(4r)^{n-i}(3dr)^i}{(n-i)!\,i!}
 \le p_n\frac{(7dr)^n}{n!}.
\]
Apply \eqref{eq:optimal} to $p_n g_n$ on the whole half-line
using \eqref{eq:padded}. The last expression is at most
$3B(112edh/H)^n Z$ by \eqref{eq:match}.
To estimate the derivative multiply by $j!r^{-j}\le(2H)^jD_j$.
This proves \eqref{eq:near}.
\end{proof}

\subsection{A single partition}

Take the maximal dyadic cubes $Q$ of side $l_Q$ with distance
at least $4l_Q$ from $A$. They cover the complement and have
disjoint interiors. Use closed cubes and let $Q^*$ be the
concentric cube of side $5l_Q/4$. Choose $a_Q\in A$ nearest
to the centre of $Q$. If $x\in Q^*$, failure of the condition
for the parent gives
\[
         3l_Q<r=\dist(x,A)<11l_Q,\qquad
                         \maxnorm{x-a_Q}\le2r .
\]
The enlarged cubes are locally finite off $A$, with overlap
at most $N_d$ by comparison of volumes.

Restore the index $l\ge1$ of the estimates. For each coordinate
of $Q$ convolve the indicator of the concentric interval of
length $9l_Q/8$ with centred uniforms of lengths
\[
          \delta_{Q,i}=\sum_l
                  \frac{2^{-l}}{512 H_l\, d_i^l(12H_l l_Q)} ,
           \qquad i\ge1 .
\]
By \eqref{eq:sumcost} their total length is at most
$24l_Q/512<l_Q/8$. The product $b_Q$ of these functions is
one on a neighbourhood of $Q$, lies between zero and one and
is supported inside $Q^*$. Fix an enumeration and put
$\chi_Q=b_Q\prod_{U<Q}(1-b_U)$. The sum is one because some
$b_Q$ is one. At any point only $N_d$ factors can contribute.
For the $l$th estimate each reciprocal length is bounded by
$2^l512H_l\,d_i^l(H_l r)$ by monotonicity. Using the derivative
estimate for the convolutions, the product rule and
$D_i D_j\le D_{i+j}$, we obtain
\begin{equation}\label{eq:partition}
 |D^\alpha\chi_Q(x)|\le (C_d\,2^l H_l)^j D_j(t_l;M^l).
\end{equation}
Here $t_l$ is computed from $H_l r$ at $x$, the same for
all cubes contributing there.

Define $f=F^0$ on $A$ and $f=\sum_Q\chi_Q G_{a_Q}$ off
$A$. At $x$ in the complement choose a cube $U$ containing
$x$. Subtract $G_{a_U}$ inside the partition sum. Apply
\eqref{eq:near} and \eqref{eq:partition} at the same scale,
using \eqref{eq:match} after the product rule. Suppressing
the index again except on the factor $2^l$, we get
\begin{equation}\label{eq:cancellation}
        |D^\alpha(f-G_{a_U})(x)|
           \le C_d B(2/3)^n (C_d\,2^l h)^j M_j .
\end{equation}
All constants denoted by $C_d$ here depend only on the dimension.
Together with \eqref{eq:anchor} this gives the required step
bound. On $A$ one can use \eqref{eq:padded} at zero.

As $x$ approaches $a\in A$, $a_U\to a$ and $n\to\infty$ for
any fixed pair used locally. The estimate of order $j+1$ in
\eqref{eq:anchor} shows
$D^\alpha G_{a_U}(x)-F^\alpha(a_U)\to0$.
Thus all derivatives off $A$ extend continuously by $F^\alpha$
on $A$. To verify differentiation at $a$, take $y$ near $a$
and let $b$ be the last point of $[a,y]$ in $A$. Between $a$
and $b$, \eqref{eq:jet} at order $j+2$ gives the first-order
expansion of $F^\alpha$ with a quadratic error. On the rest
of the segment integrate the continuous extensions of the
derivatives of order $j+1$, using a limit at $b$. The total
error in the first-order expansion is $o(\maxnorm{y-a})$.
Induction proves smoothness and the jet identity.

For any compact output cube the anchors used lie in a fixed
compact part of $A$. Indeed $r$ stays bounded there by the
distance to any one fixed member of $A$. We can enlarge the
part slightly to cover a neighbourhood. All estimates just
proved use only \eqref{eq:value}--\eqref{eq:jet} on that part.
They hold for arbitrary fields on the part, on using the fixed
anchors there, so they give continuous maps on the local steps.
Remark~\ref{rem:schedule} absorbs the factor $C_d2^l$ in
\eqref{eq:cancellation}. Passing to the indicated limits proves
continuity, also when $A$ is unbounded. If $A=\R^d$ take
$F^0$ and use the same differentiation argument. For the empty
set take zero. This proves Theorem~\ref{thm:transfer} and
completes Theorem~\ref{thm:mixed}.

\section{An exterior ball and a single family of tests}\label{sec:ball}

We turn to Theorem~\ref{thm:main}. The proof will use only the
following one-dimensional test. There are smooth functions
$G_\xi$ on $[0,1]$, $\xi>0$, such that
\begin{align}
 G_\xi^{(j)}(0)&\ge \xi^j\qquad(j\ge0),\label{eq:expjets}\\
 |G_\xi^{(j)}(x)|&\le B\,a^j M_j\exp\kap_M(\xi/b)
               \qquad(\xi>0,\ j\ge0,\ 0\le x\le1).\label{eq:expbound}
\end{align}
For the Roumieu test one requires for every $b>0$ some $a,B>0$,
and for the Beurling test for every $a>0$ some $b,B>0$.
The same $G_\xi$ must work in all estimates. There are no
relations required between functions at distinct frequencies.

\subsection{Continuing an exponential at one step}

\begin{lemma}\label{lem:join}
Let $M$ be a weight and $\common$ the common Beurling class of
any countable family of weights on the real line. For $\xi,b>0$
there is a function $f_{\xi,b}\in\common$ satisfying
\begin{equation}\label{eq:expinput}
 f_{\xi,b}(y)=e^{\xi y}\quad(y\le0),\qquad
         \|f_{\xi,b}\|_{M,33b,\R}\le\exp\kap_M(\xi/b).
\end{equation}
\end{lemma}
\begin{proof}
Put $v=\xi/b$ and
\[
   d_i=\frac1{b\max(v,\mu_i)},\qquad
   r=\sum_i d_i=z_M(v)/\xi,\qquad \delta_i=d_i+r\ell_i ,
\]
using \eqref{eq:reserve}. Apply \eqref{eq:cutoff} with $D=2$
and these lengths. The cutoff $\chi$ has derivative bounds
$(32b)^j D_j(v;M)$. Leave the exponential unchanged on the
negative side and use $e^{\xi y}\chi(y)$ on the positive side.
The two definitions agree near zero. On $0\le y\le r$ the
product rule and \eqref{eq:product} give
\[
 |f_{\xi,b}^{(j)}(y)|\le e^{\xi r}(33b)^j D_j(v;M)
       \le e^{z_M(v)+\Om_M(v)}(33b)^j M_j .
\]
At $y>r$ all derivatives vanish. For $y\le0$ one uses
$\xi^j\le b^j M_j e^{\Om_M(v)}$. This proves the stated
bound with one copy of $\Om_M$. The exponential belongs locally
to every indicated class since the roots of each weight tend
to infinity, and $\chi$ belongs to them by the reserve.
\end{proof}

\subsection{Fixed analytic maps}

We spell out the estimate needed for composition. For every
$\eta>0$ there is $C_\eta$ with
\begin{equation}\label{eq:analytic}
         M_i/i!\le C_\eta\,\eta^{j-i} M_j/j!\qquad(0\le i\le j).
\end{equation}
Indeed $j/\mu_j\to0$ by summability and monotonicity of the
reciprocals. Multiply these bounds from $i+1$ through $j$.
For a fixed real analytic map $\psi$ and compact $L$ in its
domain, derivatives of $f\circ\psi$ on $L$ are therefore
controlled by those of $f$ on $\psi(L)$, in either order of
scales. For clarity, the sum of the absolute Taylor coefficients
of degree $k\ge1$ in any coordinate of $\psi$ is at most $D^k$
uniformly on $L$. If $f$ is bounded by $B h^i M_i$ at order
$i$ and has $m$ variables, the sum for the composite at order
$j\ge1$ is at most
\[
 B D^j\sum_{i=1}^j\binom{j-1}{i-1}(mh)^i M_i/i!
            \le B C_\eta D^j(mh+\eta)^j M_j/j! .
\]
This uses only the finite Taylor formula, with the binomial
coefficient counting positive compositions of $j$. Thus a
fixed input scale gives some output scale, and an arbitrarily
small output scale is obtained by taking both $\eta$ and $h$
small. No closure under composition with arbitrary members of
the class is invoked.

\subsection{The geometric reduction}

Suppose \eqref{eq:selector} holds as in Theorem~\ref{thm:main}.
Choose $y\notin A$, use Euclidean distance here, put
$r=\dist_2(y,A)>0$, and choose $a\in A$ with $|a-y|_2=r$.
Fix $0<\lambda<r^2$. Set
\[
   \psi(x)=\frac{r^2-|x-y|_2^2}{\lambda},\qquad
   \gamma(s)=y+\sqrt{1-\lambda s/r^2}\,(a-y).
\]
Then $\psi\le0$ on $A$, $\gamma(0)=a$, and
$\psi(\gamma(s))=s$ on a neighbourhood of $[0,1]$.

For $f\in\E^{(M)}(\R)$ let
\[
                  U(f)=T(f\circ\psi)\circ\gamma .
\]
If $f,g$ agree on the negative half-line, all their derivatives
agree there, also at zero. Hence the two inputs to $T$ have
the same jet on $A$, and $U(f)=U(g)$. At zero the jet of
$U(f)$ equals that of $f$ by the chain rule. In particular
we can define
\[
                           G_\xi=U(f_{\xi,b})
\]
independently of $b$, using Lemma~\ref{lem:join} with common
class $\E^{(M)}$. This gives equality in \eqref{eq:expjets}.

For Roumieu fix $b$ and divide the inputs by
$\exp\kap_M(\xi/b)$. By \eqref{eq:expinput} and the composition
estimate they form a bounded set on every compact cube. Their
images are bounded. Apply Lemma~\ref{lem:steps} on a cube
containing the curve and then compose with $\gamma$ to obtain
\eqref{eq:expbound} by positive homogeneity. For Beurling fix
the desired scale on the curve. The composition estimate,
Lemma~\ref{lem:steps} and the composition estimate again bound
that seminorm of $U(f)$ by a constant times one input seminorm
of $f$ at some positive scale, say $33b$. Now use
\eqref{eq:expinput} at that $b$. This proves both reductions.
In fact the operator is only tested on positive multiples of
functions formed from the continuations in this proof.

\section{What the exponential test forces}\label{sec:endpoint}

\begin{proposition}\label{prop:exp}
The Beurling test \eqref{eq:expjets}--\eqref{eq:expbound} is
equivalent to \eqref{eq:strong}. The Roumieu test is equivalent
to \eqref{eq:R} with $P=M$.
\end{proposition}

\subsection{Two estimates force a short tail}

Take two instances of \eqref{eq:expbound}, with input scale,
output scale and prefactor given respectively by $(d,c,B)$ and $(b,a,A)$,
such that
\begin{equation}\label{eq:two}
                         d\le c,\qquad 64c\le b .
\end{equation}
For Roumieu take the first estimate and then choose the second
input scale large. For Beurling start with the second estimate
and then take the first output scale small. The first input
scale can always be decreased.

If \eqref{eq:strong} fails, take a sequence with
$Z=\mu_n R_{n-1}$ and $Z/n\to\infty$. Set
\[
 t=\mu_n/64,\qquad \xi=dt,\qquad q=\lfloor Z/2\rfloor,\qquad
 x=R_{n-1}/(16c),\qquad X=\xi x=dZ/(1024c).
\]
Then $x\le1$ eventually and $R_q\ge R_{n-1}/2>4cx$.
Indeed removing at most $q$ terms starting at $n$ costs at
most $q/\mu_n$. Choose $p<n$ with
$e^{\Om_M(t)}M_p=t^p$. Both the use of a smaller frequency
and the choice of the derivative $p$ are important when
quotients jump. By \eqref{eq:z} and \eqref{eq:two},
\[
 z_M(t)\le n+Z/64,\qquad
 z_M(\xi/b)\le n+X/4,\qquad X\le Z/1024 .
\]
The function $e^{\xi y}-G_\xi(y)$ has nonpositive initial
derivatives by \eqref{eq:expjets}. On $[0,x]$ its derivatives
of order $j$ are bounded by
\[
       (e^X+B e^{z_M(t)})\, e^{\Om_M(t)} c^j M_j
\]
since $\xi/c\le t$. Apply \eqref{eq:bang} at derivative $p$
and divide by $\xi^p$. For $G_\xi^{(p)}(x)$ use the second
estimate with $\Om_M(\xi/b)\le\Om_M(t)$. We obtain
\begin{equation}\label{eq:contradiction}
 e^X\le A(a/d)^p e^{n+X/4}
       +2^{-q}(2c/d)^p(B+1)e^{n+Z/64}.
\end{equation}
The first term is $o(e^X)$ and the second tends to zero,
a contradiction. This proves \eqref{eq:strong} in both cases.

For Beurling this already suffices for the point operator.
Suppose $\mu_n R_{n-1}\le Cn$. Then
\[
 R_{2n-1}\le 2C n/\mu_{2n}\le
                 2C(R_{n-1}-R_{2n-1}) .
\]
Iterating gives $R_{2^l n-1}\le(2C/(1+2C))^l R_{n-1}$.
Given $u>0$ take $K=2^l$ large enough to have
$uR_{Kn}\le n/\mu_n$ for all $n$. Since
$M_n\le M_i\mu_n^{n-i}$, this is \eqref{eq:B} with $P=M$
and $D=1$.

\subsection{An iterated gain for the Roumieu test}

Keep $C$ from \eqref{eq:strong}. Write $t=\mu_n$. We have
$e^{\Om_M(t)} M_n=t^n$ and
$z_M(t)\le(1+C)n$. From \eqref{eq:expbound} at $b=1$ there
is a fixed $H\ge1$ such that, on $0\le y\le1$ with $ty\le n$,
\[
        \left|\left(\frac{d}{dy}\right)^n
                        (e^{ty}-G_t(y))\right|\le H^n t^n .
\]
Choose $\delta>0$ with $\delta\le\min(1,1/R_0,(2eH)^{-2})$.
Then $x=\delta n/t\le1$ since $n/\mu_n\le R_0$.
For $j\le n/2$ Taylor's formula from zero, using the signs
of the initial derivatives, gives
\[
  e^{\delta n}-G_t^{(j)}(x)/t^j
       \le H^n\frac{(\delta n)^{n-j}}{(n-j)!}
       \le (eH\sqrt\delta)^n\le 1/2 .
\]
For $j>n/2$ use the derivative at zero and
$e^{\delta n}\le e^{2\delta j}$. Thus every estimate
\eqref{eq:expbound} at input $b$ gives
\[
 e^{\delta n} t^j\le 2B(a e^{2\delta})^j M_j e^{\kap_M(t/b)}
                                     \qquad(j\ge0).
\]
Taking the supremum over $j$ yields
\begin{equation}\label{eq:gain}
       \delta n+\Om_M(t/(a e^{2\delta}))
                    \le \log(2B)+\kap_M(t/b).
\end{equation}

The gain $\delta n$ can be obtained starting at \emph{any}
dilation. For $0<r\le1$ one has
$\beta(ry)\le\log^+ y+r\min(1,y)$. This is immediate for
$y\le1$. For $y\ge1$ it follows by integrating the derivative
of $\beta$ in the logarithmic variable, which is at most one.
Consequently
\[
                    \kap_M(ru)\le\Om_M(u)+r z_M(u).
\]
Fix $r$ with $r(1+C)\le\delta/2$. Given $D\ge1$ use
\eqref{eq:gain} at input $b=D/r$ and set
$D'=\max(1,a e^{2\delta})$. Then, with $c_D$ independent of $n$,
\begin{equation}\label{eq:drop}
     \tfrac12\delta n+\Om_M(\mu_n/D')
                       \le\Om_M(\mu_n/D)+c_D .
\end{equation}
Starting at $D=1$ and iterating a finite number of times,
for every $L\ge1$ we obtain $H_L,C_L\ge1$ such that
\[
              n\log L+\Om_M(\mu_n/H_L)
                         \le\Om_M(\mu_n)+\log C_L .
\]
Use the $i$th term on the left and the exact $n$th term on the
right. We obtain
$L^n M_n\le C_L H_L^i M_i\mu_n^{n-i}$.
Since $\mu_n\le C v_n$, choosing $L=b\max(1,C)$ gives
\eqref{eq:R} for $P=M$.

\subsection{Comparison with the point criteria}

Conversely either sufficient point condition just obtained gives
a continuous linear right inverse at the origin by
Theorem~\ref{thm:mixed}. Apply it to the jet of a function
and then use Section~\ref{sec:ball} with $A=\{0\}$. This gives
the corresponding exponential test, proving
Proposition~\ref{prop:exp}.

We include the short comparison of \eqref{eq:R} for $P=M$
with \eqref{eq:pet}. Here a direct numerical argument suffices. Using
\eqref{eq:R} at $b=1$, $n=2k$, $i=k$ gives
$\mu_k^k\le M_{2k}/M_k\le C H^k v_{2k}^k$.
Thus $\mu_k R_{2k-1}=O(k)$ and adding the $k$ intervening
reciprocals proves \eqref{eq:strong}.

We may now replace $v_n$ by $\mu_n$ in \eqref{eq:R}. In one
direction an estimate with $\mu_n$ gives one with $v_n$ by
$\mu_n\le C v_n$. To see the other direction, take
$m=\lfloor n/2\rfloor$ for $n\ge2$. Then $v_m\le\mu_n$ by
summing reciprocals up to $n$. For $i\le m$ apply
\eqref{eq:R} with $b^2$ at $m$ and use
$M_n/M_m\le\mu_n^{n-m}$. The factor $b^{n-2m}$ is at most
$b$. For $i>m$ use $b^n\le b^{2i}$ directly. Thus the
remaining condition is
\begin{equation}\label{eq:logtest}
 \forall D>0\ \exists A,B\ge0\quad
       \sum_{j=i+1}^n\log(\mu_n/\mu_j)\ge Dn-Ai-B
                        \qquad(0\le i\le n,\ n\ge1).
\end{equation}
For $n=lk$, $i=k$, this forces arbitrarily large lower limits
of the averages when $D$ and then $l$ are chosen large.
This is \eqref{eq:pet}. Conversely given $D>0$, take $l$
so that the averages on $(k,lk]$ are at least $4D$ for
all large $k$. Put $k=\lfloor n/l\rfloor$. For $i\le k$
the sum in \eqref{eq:logtest} is at least $4D(l-1)k\ge Dn$
for large $n$. For $i>k$ take $A=Dl$. Enlarge $B$ for the
remaining indices.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
A continuous projection onto the flat ideal gives
\eqref{eq:selector} by subtraction from the identity. The
reduction in Section~\ref{sec:ball} and Proposition~\ref{prop:exp}
give the point criterion. Theorem~\ref{thm:transfer} then gives
extension on every closed set. Finally an extension $E$ for
$A$ gives the projection $\Id-E\jA$. The numerical
characterizations follow from the preceding arguments.
\end{proof}

\subsection{A countable obstruction at one boundary point}

\begin{corollary}\label{cor:countable}
In Theorem~\ref{thm:main} one can test the conclusion on a
prescribed countable set of actual inputs, with the outputs
examined on just one curve.
\end{corollary}
More precisely, use $\psi,\gamma$ from Section~\ref{sec:ball}
and put
\[
 \Xi=\{\mu_n:n\ge1\}\ \cup\
                  \{\mu_n/(64m):n,m\ge1\},\qquad
 I_{\xi,q,k}=2^k f_{\xi,q}\circ\psi
       \quad(\xi\in\Xi,\ q\in\Q_{>0},\ k\in\Z).
\]
Fix any one choice of the functions in Lemma~\ref{lem:join}
with $\common=\E^{(M)}$. The equivalent assertions hold if
and only if there are smooth $G_\xi$ on $[0,1]$, satisfying
\eqref{eq:expjets} for $\xi\in\Xi$, with the following property.
For any set of labels for which the $I_{\xi,q,k}$ are bounded
in $\E^{[M]}(\R^d)$, the functions $2^kG_\xi$ are bounded
in the indicated derivative bounds on $[0,1]$. Thus the test
involves a single output per frequency and does not compare
sums or differences of inputs.

\begin{proof}
One direction follows by taking the outputs of the representative
map along $\gamma$. For the other direction fix a positive
rational $q$ in the Roumieu case. Choose $k$ for each $\xi$ so
that $1/2<2^k\exp\kap_M(\xi/q)\le1$. The inputs are bounded by
\eqref{eq:expinput} and analytic composition. The output bound
gives \eqref{eq:expbound} at $b=q$ up to a factor two. We may
always decrease $b$. For the Beurling case use the argument of
Lemma~\ref{lem:steps} on the labelled inputs. Dyadic rescalings
suffice since any positive rescaling can be rounded down within
a factor two. For each requested output seminorm this gives a
bound by a constant times a fixed input seminorm on all the
labels. Apply analytic composition and take $q$ small enough
for \eqref{eq:expinput} to apply at that input scale.

In the proof of \eqref{eq:contradiction} the first input
parameter $d$ can be decreased to $1/m$ for some integer $m$.
The only frequencies needed there are $d\mu_n/64$, and the
iteration \eqref{eq:drop} uses only $\mu_n$. Thus the proof
goes through on $\Xi$.
\end{proof}

\section{Two estimates on realizable jets}\label{sec:order}

We now let the weight vary between input and output. Take
$W\le V\le U$ term by term and let $\common$ again be the
intersection of countably many Beurling classes on the line.
Write $Jf=(f^{(i)}(0))_{i\ge0}$.

\begin{theorem}[Comparison from two estimates]\label{thm:comparison}
Let $T\colon\common\to C^\infty[0,1]$ be linear with
\[
              JTf=Jf,\qquad Jf=0\ \Longrightarrow\ Tf=0 .
\]
Suppose, with positive constants and $I=[0,1]$, that
\begin{align}
 \|Tf\|_{U,a,I}&\le B\|f\|_{V,b,[-R,R]},\label{eq:large}\\
 \|Tf\|_{V,c,I}&\le B\|f\|_{W,d,[-R,R]},\label{eq:small}\\
              d&\le c,\qquad b/D_*\ge4096c ,\notag
\end{align}
where $D_*=49e^2$. A bound with infinite right side is vacuous.
Then there are $L,C\ge1$ with
\begin{equation}\label{eq:comparison}
    \kap_U(t)\le\Om_W(Lt)+C\quad(t>0),\qquad
                  W_k\le e^C L^k \Le_k(U)\quad(k\ge0).
\end{equation}
\end{theorem}

The constant in the integral inequality is additive.
Allowing a multiplier on $\Om_W$ would lose the coefficient
conclusion for irregular weights. The weight $V$ is used in
both estimates, and disappears from the conclusion.

\subsection{A polynomial in the frequency}

Write $r=b/D_*$, $g_k=T(y^k/k!)$ and
\[
   f_{p,\xi}(y)=\cos(\xi y-p\pi/2),\qquad
           F_{p,\xi}=Tf_{p,\xi},\quad p\in\N,\quad \xi>0 .
\]
The input functions are in $\common$. The first estimate and
\eqref{eq:core} can be applied to a different representative
of each coordinate jet. Since $T$ annihilates flat functions,
\begin{equation}\label{eq:twoest}
 |g_k^{(j)}(x)|\le \frac{B a^j U_j}{r^k\Le_k(V)},\qquad
 |F_{p,\xi}^{(j)}(x)|\le B c^j V_j
                                  e^{\Om_W(\xi/d)} .
\end{equation}
The second inequality uses \eqref{eq:small} directly.

Linearity and \eqref{eq:large} give
\begin{equation}\label{eq:waves}
 F_{p,\xi}^{(j)}(x)=
       \sum_{k\ge0}\cos((k-p)\pi/2)\,g_k^{(j)}(x)\,\xi^k .
\end{equation}
Indeed the input remainder after terms $k<m$ has
$(V,b,[-R,R])$ norm at most
\[
                2^{-m}\exp(2\xi R+\Om_V(2\xi/b)).
\]
For its derivative of order $i$, insert $2^k2^{-m}\ge1$
in the absolute sum over $k\ge\max(i,m)$ and sum the
exponential series. This proves \eqref{eq:waves} without a
continuity assumption outside the given estimates.

\subsection{Preserving too many oscillations}

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
Choose $J_0\ge e^{64}$ and then $L$ so large that
\[
             1024cJ_0\ge\max(a,2c),\qquad
                   L\ge J_0\max(1,2048c/d).
\]
If the first assertion in \eqref{eq:comparison} fails for
this $L$ and all $C$, there are arbitrarily large $t$ with
$\Om_W(Lt)<\kap_U(t)$. Along these $t$ write
\[
 Z=z_U(t),\quad z=z_V(J_0 t),\quad N=\lfloor z/2\rfloor,
                    \quad m=16N .
\]
Both $Z$ and $z$ tend to infinity. By order and
\eqref{eq:dilation},
\[
 z\ge\kap_U(J_0 t)-\Om_W(Lt)\ge64 Z .
\]
Choose $p$ at which $t^p/U_p=e^{\Om_U(t)}$. Set
\[
          s=1024cJ_0 t,\qquad x=m\pi/s,\qquad s\le\xi\le 2s .
\]
Then $x\to0$ since $z=o(t)$. Also
$4cx<R_N(V)$ by \eqref{eq:z}, since
$R_N(V)\ge z/(2J_0 t)$. The input wave itself satisfies the
second estimate in \eqref{eq:twoest} with constant one, by
$d\le c$ and $W\le V$. As $F_{p,\xi}-f_{p,\xi}$ is flat at
zero, \eqref{eq:bang} gives
\begin{align*}
 \frac{|F_{p,\xi}^{(p)}(x)-\xi^p\cos(\xi x)|}{\xi^p}
 &\le (B+1)2^{-N}\frac{(2c)^p V_p}{\xi^p}e^{\Om_W(\xi/d)}\\
 &\le (B+1)2^{-N}e^{Z}=o(1).
\end{align*}
Here $\xi\ge 2ct$, $\xi/d\le Lt$, and
$\Om_W(Lt)-\Om_U(t)<Z$.

Truncate \eqref{eq:waves} at $k<m$ with $j=p$, calling the
resulting polynomial $P(\xi)$. Since $\xi/r\le J_0t/2$ and
$(J_0t)^k/\Le_k(V)\le e^{\kap_V(J_0t)}$ by
Lemma~\ref{lem:dual}, we have
\begin{align*}
 \frac{|F_{p,\xi}^{(p)}(x)-P(\xi)|}{\xi^p}
 &\le 2B\,2^{-m}\exp(\kap_V(J_0t)-\Om_U(t))\\
 &\le 2B\,2^{-m} e^{z+Z}=o(1).
\end{align*}
We used $\xi\ge at$ and $\Om_V(J_0t)\le\Om_W(Lt)$.
The two little-oh bounds are uniform on the frequency band.

At the $m+1$ equally spaced points $\xi_i=s+is/m$,
$0\le i\le m$, the cosine is $(-1)^i$ since $m$ is even.
Hence the real polynomial $P$ has strictly alternating signs
there. Its $m$th finite difference is nonzero, impossible for
degree less than $m$. This proves the first assertion.
Finally
\[
 W_k=\sup_{t>0} (Lt)^k e^{-\Om_W(Lt)}
                \le e^C L^k\sup_{t>0}t^k e^{-\kap_U(t)}
                \le e^C L^k\Le_k(U)
\]
by log-convexity and Lemma~\ref{lem:dual}.
\end{proof}

\section{Complementation for ordered weight families}\label{sec:ordered}

Let $\wtM=(M^l)$ be increasing for a Roumieu union or decreasing
for a Beurling intersection. Write $\E^{[\wtM]}$ for the
indicated class and $\common=\bigcap_l\E^{(M^l)}(\R)$.
The order here is on the sequences themselves.

\begin{theorem}\label{thm:flatmatrix}
The following are equivalent.
\begin{enumerate}
\item The ideal of functions flat at the origin is complemented
in $\E^{[\wtM]}(\R)$.
\item There is a linear map $T\colon\common\to C^\infty[0,1]$
preserving the jet at zero and annihilating all functions flat
there, with estimates
\begin{equation}\label{eq:matrixstep}
       \|Tf\|_{U,a,[0,1]}\le B\|f\|_{V,b,[-R,R]} .
\end{equation}
In the Roumieu case for every $V\in\wtM$ and $b>0$ one can
choose $U\in\wtM$ and $a>0$. In the Beurling case for every
$U,a$ one can choose $V,b$. The positive $B,R$ can depend
on all these choices.
\item Every closed set in every dimension admits continuous
linear extension of all Whitney jets in the same class.
\end{enumerate}
One may replace $T$ in \textup{(ii)} by a linear map with flat
outputs which fixes the restrictions of flat inputs, keeping
the same order of estimates.
\end{theorem}
\begin{proof}
For \textup{(i)} subtract the projection from the identity.
In the Beurling case the estimates follow from continuity,
since the family is decreasing. In the Roumieu case multiply
the input first by a fixed cutoff in $\common$ supported in
$[-1,1]$ and equal to one near zero. This does not affect the
output. The inputs with a given local step bound after this
localization form a bounded set, by the product estimate.
Lemma~\ref{lem:steps} gives \eqref{eq:matrixstep}.
The replacement in the final assertion follows by subtracting
from restriction in either direction, enlarging the output
weight and scale in the union case or decreasing the input
weight and scale in the intersection case, and taking $R\ge1$.

For \textup{(ii)} we first obtain
\begin{align}
 &\forall W\in\wtM\ \exists U\in\wtM:
                   W\subexp\Le(U) &&\text{in the union},\label{eq:orderR}\\
 &\forall U\in\wtM\ \exists W\in\wtM:
                   W\subexp\Le(U) &&\text{in the intersection}.\label{eq:orderB}
\end{align}
For \eqref{eq:orderR} start with $(W,d)$, $d=1$, in
\eqref{eq:small} and enlarge the resulting $V,c$ so that
$W\le V$, $d\le c$. Take $b=4096D_*c$ and obtain
\eqref{eq:large}, increasing $U$ to ensure $V\le U$.
For \eqref{eq:orderB} start with $(U,a)$, $a=1$, in
\eqref{eq:large}. Decrease the resulting $V$ to ensure
$V\le U$. Take $c=b/(4096D_*)$ and obtain \eqref{eq:small},
decreasing $W,d$ if necessary. In either case increase the
two constants and radii to common values and use
Theorem~\ref{thm:comparison}.

Now let $g_n=T(y^n/n!)$. Whenever \eqref{eq:matrixstep}
holds we have, by \eqref{eq:core},
\begin{equation}\label{eq:convert}
       \|g_n\|_{U,a,[0,1]}
             \le B (D_*/b)^n/\Le_n(V).
\end{equation}
For a prescribed Roumieu input step $(W,d)$, first choose $V$
with $W_n\le C K^n\Le_n(V)$ by \eqref{eq:orderR}.
Apply \eqref{eq:convert} at input scale $b\ge d K D_*$.
This gives \eqref{eq:column} for $p_n=d^n W_n$.
For a prescribed Beurling output step $(U,a)$, first obtain
$V,b$ in \eqref{eq:convert} and then take
$W_n\le C K^n\Le_n(V)$ by \eqref{eq:orderB}. Use input
scale $d\le b/(K D_*)$ for $W$.

The columns are known only on $[0,1]$. Extend each to $[-1,1]$
by $(-1)^n g_n(-x)$ on the left. At the origin the only
possible nonzero derivative has order $n$, so the two jets
agree. Now Theorem~\ref{thm:transfer} gives \textup{(iii)}.
A right inverse at one point gives \textup{(i)} by subtraction
as before.
\end{proof}

\begin{corollary}\label{cor:hyper}
Suppose a closed set $A$ has a point $x_0$ at which, locally,
$A$ is contained in a nonsingular real analytic hypersurface. If the ideal
of functions flat on $A$ is complemented in $\E^{[\wtM]}(\R^d)$,
then \textup{(iii)} of Theorem~\ref{thm:flatmatrix} holds.
\end{corollary}
\begin{proof}
In a neighbourhood of $x_0$ take an analytic defining function
$\rho$ with nonzero differential and a transverse analytic
curve $\gamma$ through $x_0$ with $\rho(\gamma(s))=s$.
By multiplying $\rho$ by a constant we can use $0\le s\le1$.
Multiply $f\circ\rho$ by a fixed common cutoff supported in
the neighbourhood and equal to one near $x_0$, and extend
by zero. For $f\in\common$ this is in the ambient class. If
$f$ is flat at zero the product is flat on $A$. Subtract the
flat projection from the identity and restrict its output to
$\gamma$. The resulting operator preserves the jet at zero
and annihilates flat inputs. The estimates of
Section~\ref{sec:ball} applied to each involved weight,
together with the fixed support, give \eqref{eq:matrixstep}.
\end{proof}

\subsection{Why the ordering matters}

Consider a log-convex weight $U$ with first quotient one and
constant log quotient $4^j$ for $2^j<k\le2^{j+1}$, $j\ge0$.
Keep the vertex at zero in the polygonal graph of $\log U_k$.
In one copy keep the vertices at $2^{2j}$ and in a second
copy those at $2^{2j+1}$, $j\ge0$. Join consecutive retained
vertices by chords and exponentiate. Call the two resulting
sequences $V,W$ and write $X=\min(V,W)$. Then
\begin{equation}\label{eq:cross}
               \Lc(X)=U,\qquad X\not\subexp U .
\end{equation}
Indeed $U\le X$ and equality holds at every original vertex.
At the midpoint of $[2^j,2^{j+1}]$, $j\ge1$, the chord
starting one vertex earlier exceeds the original log graph by
$2^{j-1}(4^j-4^{j-1})/3$. The other chord, ending one vertex
later, has excess $2^{j-1}\,2(4^{j+1}-4^j)/3$. Dividing the
smaller excess by the midpoint still gives a quantity tending
to infinity.

Each of $U,V,W$ satisfies \eqref{eq:strong}. The constant
quotient blocks have endpoint ratio at most four, and the
ratios between successive block quotients eventually exceed
eight, so their contributions to the tail form a bounded
geometric sum after normalization. On the line the Beurling
intersection for $V,W$ is topologically $\E^{(U)}$.
Indeed localize by a cutoff from \eqref{eq:reserve} and apply
\eqref{eq:interpolate} to bounds $B h^j X_j$, with $h$ as
small as needed. This proves the estimate on any smaller
compact interval. The reverse inclusion follows from $U\le X$.

Thus its flat ideal at zero is complemented, yet the full
sequence intersection at zero cannot be realized. For example
choose indices $k_l\uparrow\infty$ with
$X_{k_l}/U_{k_l}\ge l^{2k_l}$. The sequence equal to
$X_{k_l}/l^{k_l}$ on those indices and zero elsewhere belongs
to both Beurling sequence spaces but fails even a Roumieu bound
for $U$. Regularizing a function space by log-convexification
can change the corresponding space of formal jets.

\section{Separating the two tests and finding maximal sources}\label{sec:examples}

\subsection{When the source is strongly log-convex}

\begin{proposition}\label{prop:strongsource}
If $P_n/n!$ is log-convex, \eqref{eq:R} implies \eqref{eq:B}.
The converse fails even for Gevrey weights.
\end{proposition}
\begin{proof}
Choose $A\ge1$ with $P_j\le A^j M_j$ by \eqref{eq:R}.
Fix $0\le i<n$ and put
$x=(P_n/(A^n M_i))^{1/(n-i)}$. Then
\[
          \frac{P_n/n!}{P_i/i!}\ge(Ax/n)^{n-i}.
\]
For $m=Kn$, $K\ge2$, log-convexity gives
\[
 P_m\ge P_n(Ax/n)^{m-n}m!/n!
           \ge(A/e)^m M_i(mx/n)^{m-i} .
\]
The last inequality uses $m!\ge(m/e)^m$ and $n!\le n^n$.
Apply \eqref{eq:R} at $m,i$. We obtain
\[
       (x R_{Kn}/n)^{m-i}\le C_b(e/(bA))^m H_b^i .
\]
Choose $b>e$ and take the $(m-i)$th root. Since $i<n$,
the upper limit of the supremum over $n,i$ as $K\to\infty$
is at most $e/(bA)$. Let $b\to\infty$. This is
\eqref{eq:B} with $D=A$. For the converse take
$P_n=M_n=(n!)^2$ in Theorem~\ref{thm:main}.
\end{proof}

\subsection{Log-convexity alone does not suffice}

We construct two weights $P,M$ for which \eqref{eq:R} holds
but \eqref{eq:B} fails. Put $N_1=1$, $H_j=j+2$,
$L_j=H_jN_j$, $N_{j+1}=2L_j$. Both first quotients are one.
For each $j\ge1$ abbreviate $N=N_j$, $L=L_j$, $H=H_j$.
Use the following constant quotients on the two successive
blocks, with $T_j=A_j/H_j$.
\[
\begin{array}{c|cc}
 k &(N,L] &(L,2L]\\ \hline
 M_k/M_{k-1} & A_j & B_{j+1}\\[2pt]
 P_k/P_{k-1} & T_j & B_{j+1} H^{(L-N)/L}
\end{array}
\]
Choose the constants from left to right. Make $T_j$ at least
$e^j$ times the largest preceding quotient of either sequence,
and $B_{j+1}\ge e^j A_j$. Require also that for each sequence
the sum of reciprocal quotients on each new block be at most
half its value on the preceding block, starting with the first
quotient as a block. These requirements are compatible since
the lengths are fixed. They give two log-convex nonquasianalytic
weights. The adjustment on the second block ensures
$P_{2L}=M_{2L}$, and $P\le M$ everywhere.

Write $Y_{ni}=P_n/(M_i v_n^{n-i})$ with $v_n$ taken from
$M$. Condition \eqref{eq:R} is equivalent to boundedness of
$Y_{ni}^{1/n}$ and
\begin{equation}\label{eq:little}
 Y_{ni}^{1/n}\longrightarrow0
       \quad\text{whenever } n\to\infty,\quad i/n\to0 .
\end{equation}
For the reverse implication, given $b$ use \eqref{eq:little}
for $i\le\delta n$ with $\delta>0$ small and $n$ large,
and absorb the global exponential bound into $H^i$ for
$i>\delta n$.

For $N<n\le L$ we have $v_n\ge n T_j/(2N)$ by the tail
condition on the blocks. Thus, putting $B_1=1$,
\[
       Y_{ni}\le (2N/n)^{n-i}
           \begin{cases}
             (B_j/T_j)^{N-i},& i<N,\\
             1,&i\ge N .
           \end{cases}
\]
This gives \eqref{eq:little} when $n/N\to\infty$, and also
when $n/N$ is bounded, now by the first case. For
$L<n\le2L$ we have $v_n\ge B_{j+1}/2$. Use $P_n\le M_n$
to obtain
\[
                    Y_{ni}\le 2^{n-i}
                        (A_j/B_{j+1})^{\max(L-i,0)} .
\]
This again gives \eqref{eq:little} and the uniform bound.
However at $n=2N$, $i=N$, condition \eqref{eq:B} would imply
\[
                     u\,T_j R_{2KN}/(2N)\le D^2 .
\]
For every fixed $K$, the portion of this tail through $L$
alone has $T_j R_{2KN}/N\ge1-2K/H$. Taking $u>2D^2$ and
then $j$ large contradicts the inequality.

\subsection{Maximal sources}

For a fixed target $M$, order the source sequences by
$\subexp$, identifying equivalent ones. We allow arbitrary
positive normalized sources.

\begin{theorem}\label{thm:maximal}
For Beurling extension a maximal source exists if and only if
\eqref{eq:strong} holds. For Roumieu extension a maximal source
exists if and only if both \eqref{eq:strong} and \eqref{eq:pet}
hold. In these cases there is a largest source, equivalent to
$M$. In all other cases every admissible source can be strictly
enlarged. If it is log-convex, or log-convex after division by
the factorial, the enlargement can preserve this property.
\end{theorem}
\begin{proof}
The common upper bound is $\Le(M)$, by \eqref{eq:optimal}.
Under \eqref{eq:strong} this is equivalent to $M$, since
$M_n/M_i\le\mu_n^{n-i}\le(Cv_n)^{n-i}$. The assertion in
this case follows from Theorem~\ref{thm:main} and the
enlargement argument below.

Suppose \eqref{eq:strong} fails. Along a sequence of $k$ with
$\mu_kR_{k-1}/k\to\infty$ we have $R_{lk}/R_{k-1}\to1$
for every fixed integer $l\ge1$. For fixed $l\ge2$ and
$n=lk$, $v_n<\mu_k$ eventually. Thus the minimum defining
$\Le_n(M)$ is attained at some $i<k$. For $P=\Le(M)$,
\eqref{eq:R} with $b=2$ would imply $2^{lk}\le C H^k$,
impossible if $2^l>H$. For \eqref{eq:B} take $l=2$.
We would have
$(uR_{Kn}/R_{n-1})^{n-i}\le D^n$, impossible for
$u>D^2$ and $k$ large. Hence the upper bound is inadmissible
for either test.

Suppose now that $\Le(M)$ is inadmissible for the test in
question and $P$ passes it. We have
$\limsup_n(\Le_n(M)/P_n)^{1/n}=\infty$. We construct
$Q\subsmall\Le(M)$ with $Q\not\subexp P$, keeping
$Q_n/n!$ log-convex. Put
\[
    \tau_i=i/\mu_i+R_{i-1},\qquad
    S_n=n!\prod_{i=1}^n\frac1{\tau_i}.
\]
This is the descendant up to geometric normalization
\cite[Section 4]{RS}. The numbers $\tau_i$ are nonincreasing
to zero. Since $\Le_n(M)=\prod_{i=1}^n\min(\mu_i,v_n)$,
\[
                  S_n\le\Le_n(M)\le (2e)^n S_n .
\]
Indeed $i/\tau_i\le\min(\mu_i,v_n)$ for $i\le n$, and
$\tau_i\le n/\mu_i+R_{n-1}$ gives
$\tau_i\min(\mu_i,v_n)\le2n$. Multiply and use $n!\ge(n/e)^n$.

Choose indices $n_l$ strictly increasing with
$(S_{n_l}/P_{n_l})^{1/n_l}\ge l^2$. Put
$u_i=1/\tau_i$, and $a_i=l$ for $n_{l-1}<i\le n_l$,
$n_0=0$. Set $d_1=1$ and
$d_i=\min(a_i,d_{i-1}u_i/u_{i-1})$ for $i>1$.
Both $d_i$ and $u_i/d_i$ are nondecreasing. Moreover
$d_i\to\infty$, since if bounded it would eventually follow
a positive multiple of $u_i$. Now put
$Q_n=n!\prod_{i=1}^n(u_i/d_i)$. This has the stated properties,
using $d_i\le l$ through $n_l$. By
Corollary~\ref{cor:mixedtypes} it passes both tests. Each
test is preserved by finite maxima, taking the larger constants
and, for \eqref{eq:B}, the larger $K$ at a given $u$. Hence
$\max(P,Q)$ is the desired strict enlargement. Taking a maximum
preserves either log-convexity property by convexity of the
piecewise linear interpolants at the integers.
\end{proof}

\section{Weight functions and the return of geometry}\label{sec:weightfunction}

The distinction between one sequence and an ordered family in
Theorems~\ref{thm:main} and~\ref{thm:flatmatrix} is essential.
Consider a continuous nondecreasing weight function $\omega$
vanishing on $[0,1]$, with $\omega(2t)=O(\omega(t))$,
$\log t=o(\omega(t))$ at infinity, $\phi(x)=\omega(e^x)$
convex, and $\int_1^\infty\omega(t)\dd t/t^2<\infty$.
Put
\[
     W^a_j=\sup_{t>0}t^j e^{-\omega(t)/a}
          =\exp(\phi^*(aj)/a),\qquad
     \phi^*(u)=\sup_{x\ge0}(ux-\phi(x)).
\]
These normalized log-convex sequences have roots tending to
infinity and are weights by \eqref{eq:integral}, since
$\Om_{W^a}\le\omega/a$. They increase with $a$.
The Braun--Meise--Taylor classes use the bounds $C W^a_j$
for some $a>0$ or for every $a>0$ on each compact set
\cite[Sections 11--12]{Survey}. They are precisely our union
or intersection over $W^l$ or $W^{1/l}$, respectively.
Indeed for each $b\ge1$ doubling gives $D\ge1$ with
$\omega(bt)\le D(1+\omega(t))$ and hence
\begin{equation}\label{eq:absorb}
                       b^j W^a_j\le e^{1/a} W^{Da}_j .
\end{equation}

\begin{proposition}\label{prop:nobmt}
For the Roumieu class of any such weight function the ideal
of functions flat at one point of the line is not complemented.
The same holds on any closed set satisfying the local
hypothesis of Corollary~\ref{cor:hyper}.
\end{proposition}
\begin{proof}
Otherwise the point problem splits. Use the globally bounded
exact columns from Theorem~\ref{thm:transfer} and absorb scales
as in \eqref{eq:absorb}. For some $h,B$ and for every $a>0$
with a corresponding constant $B_a$ we would have
\[
        \|g_n^{(2n)}\|_\infty\le B W^h_{2n}/W^1_n,\qquad
                        \|g_n\|_\infty\le B_a/W^a_n .
\]
Interpolate at $n$ as in \eqref{eq:interpolate}, using
$g_n^{(n)}(0)=1$. Since $W^h_{2n}=(W^{2h}_n)^2$, we get
\[
        \psi(an)+\psi(n)
           \le 2\psi(2hn)+C+O_a(1/n),\qquad
                      \psi(u)=\phi^*(u)/u ,
\]
where $C$ is independent of $a$. By \eqref{eq:absorb} with
$b=e^{C+3}$ and $a=1$, there is an integer $H\ge\max(2,2h)$
such that $\psi(Hn)-\psi(n)\ge C+2$ for all large $n$.
Here $\psi$ is nondecreasing by convexity. Use $a=H^3$,
$n=H^j$ in the preceding upper bound and put
$d_j=\psi(H^{j+1})-\psi(H^j)$. We obtain
\[
                       d_{j+1}+d_{j+2}\le d_j+C+o(1).
\]
Thus eventually $d_{j+1}\le d_j-1$, a contradiction.
\end{proof}

Nevertheless even a half-line can admit a linear extension in
the Roumieu class. Here is a concrete example using the
reflection formula of Seeley \cite{Seeley}. Take
$\omega(t)=(\log^+t)^2$ for $t>0$, so $W^a_j=e^{a j^2/4}$.
Localize the input on $(-\infty,0]$ by a fixed cutoff equal
to one near zero and vanishing before $-1$. Call the resulting
function $f$. A Whitney jet on this half-line is precisely
the derivative field of its value function with the indicated
bounds up to zero, by \eqref{eq:jet} and Taylor's formula.
Leave the original data untouched on the half-line. On $x>0$
use
\[
          \sum_{l\ge0}c_l f(-2^l x),\qquad
          c_l=\prod_{\substack{k\ge0\\k\ne l}}
                         \frac{1+2^k}{2^k-2^l} .
\]
The product converges for each $l$. Its absolute value, also for
partial products through any $N\ge l$, is at most
$C\,2^{-l(l+1)/2}$, by factoring powers of two and using
$\prod_{k\ge1}(1-2^{-k})>0$. Lagrange interpolation at
$-2^l$, $0\le l\le N$, evaluated at $1$, then gives
$\sum_l c_l(-2^l)^j=1$ by dominated convergence. The sum of
absolute values at order $j$ is bounded by $C e^{Cj^2}$
by completing the square. This cost is absorbed by increasing
$a$. The derivative series converge uniformly and give the
required jets at zero. Only a fixed compact part of the input
is used on the positive side, giving continuity.

For comparison, in the Beurling case the classical theorems
of Meise and Taylor \cite{MT} and Franken \cite{Franken},
see \cite[Theorems 12.6 and 12.14]{Survey}, distinguish strong
weight functions from strong $(\mathrm{DN})$-weights. With
a strong weight the point splits exactly under the latter
condition, whereas compact domains with real analytic boundary
admit extension without it. Theorem~\ref{thm:flatmatrix} shows
that even complementation on the realizable point jets forces
the full point conclusion. In particular, for
$\omega(t)=(\log^+ t)^2$ the integral
$\int_1^\infty\omega(tu)\dd u/u^2$ is bounded by a constant
times $1+\omega(t)$, but the $(\mathrm{DN})$ inequality
$\omega^{-1}(Ct)\omega^{-1}(\delta t)\le\omega^{-1}(t)^2$
cannot hold for large $t$ for any $\delta>0$ when $C>4$.
Thus the distinction between a single point and a set with
interior is present in both types.

\par\medskip
\phantomsection\addcontentsline{toc}{section}{References}
\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/046a300015f81fab80bb1286d989c0f4fc5ae1d5/linear-whitney}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/046a300015f81fab80bb1286d989c0f4fc5ae1d5/linear-whitney/Routes.lean}{Formal statements}}\par

\end{document}